\documentclass[11pt]{amsart}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[hidelinks,pdfauthor={Yutong Zhang and Yaoran Yang},
 pdftitle={The generalized period conjecture for the category generated by 1-motives}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Ga}{\mathbb G_a}
\newcommand{\dR}{\mathrm{dR}}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\MT}{MT}
\numberwithin{equation}{section}
\title[Generalized periods of 1-motives]{The generalized period conjecture
for the category generated by 1-motives}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address[Yutong Zhang and Yaoran Yang]{School of Mathematics,
Sichuan University, Chengdu, China}
\date{December 13, 2026}

\begin{document}

\begin{abstract}
Assuming the approximation, comparison and monodromy statements
in Section~\ref{sec:compare}, we prove Andr\'e's generalized period
inequality for the Tannakian category generated by $1$-motives.
For an object $N$ over an algebraically closed subfield $K_0$ of
$\C$ with period matrix $P_N$, the inequality is
$\trdeg_{\Q}K_0(P_N)\ge\dim\MT(N)$.
The abelian variety, the extension by a torus and the marked
points may all vary. We bound the logarithmic heights of the
de Rham coordinates of Hodge tensors and of morphisms of
$1$-motives. These bounds give exact identities at algebraic
approximations to the parameters and periods. The Hodge filtration
determines the remaining block from the lattice to the torus
modulo the Lie algebra of the arithmetic group. We use the resulting
differential inclusion to deduce the inequality for tensor
subquotients.
\end{abstract}
\maketitle

\section{Periods with a varying field of definition}

Let $k=\overline{\Q}\subset\C$. For an algebraically closed
subfield $K_0$ of $\C$ let $\mathcal M_1^\otimes(K_0)$ be the
Tannakian subcategory of rational Nori motives generated by
Deligne $1$-motives. For $N$ in this category let $P_N$ be
the comparison matrix from a rational Betti basis to a de Rham
basis over $K_0$. Its inverse generates the same field over $K_0$.
Write $\MT(N)$ for the Mumford--Tate group of its Hodge realization.

\begin{theorem}\label{main}
Assume \textup{(A1)--(A3)} of Section~\ref{sec:compare}. Then
for every $N\in\mathcal M_1^\otimes(K_0)$,
\begin{equation}\label{prediction}
    \trdeg_\Q K_0(P_N)\ \ge\
    \dim\MT(N)=\dim\operatorname{Gal}_{\mathrm{mot}}(N).
\end{equation}
Suppose further that $K_0$ has finite transcendence degree.
For a finite direct sum $M$ of $1$-motives, choose a tuple $b$
of parameters as in Section~\ref{sec:conclusion}.
Let $W$ be a smooth affine open in the $k$-Zariski closure of
$x=(b,P_M)$ containing $x$. Write $C$ for the analytic comparison
in a local Betti marking and $\sigma$ for the matrix coordinate on
$W$. Then $C(x)=\sigma(x)=P_M$ and
\[
                \Lie\MT(M)_\C\subseteq
                \im d(C^{-1}\sigma)_x .
\]
\end{theorem}

In \eqref{prediction} the transcendence degree is taken over
$\Q$, so it counts the parameters of definition as well as the
periods. This is the form of the generalized period conjecture in
\cite[Conjecture~1.2]{BPSS}. The group equality follows from
Andr\'e's theorem \cite{Andre}. The comparison torsor over $K_0$
gives $\trdeg_{K_0}K_0(P_N)\le\dim\MT(N)$. For $K_0=k$ the two
bounds give equality.

A $1$-motive consists of a lattice mapping into an extension
of an abelian variety by a torus. For a lattice mapping into
a torus, the corresponding generalized period conjecture is
equivalent to Schanuel's conjecture \cite[Section~4]{BPSS}.
For unrestricted $1$-motives it gives the semi-abelian conjecture
of \cite[Conjecture~4.5]{BPSS}. Even without marked points, an
abelian variety with Mumford--Tate group $\mathrm{GSp}_{2g}$ may
be approximated by fibers with additional Hodge tensors.
Two approximating components may have Mumford--Tate groups of
the same dimension but with different defining ideals.

\subsection*{Outline of the proof}
The transport argument in Section~\ref{sec:compare} reduces the
problem to proving $C(p)^{-1}\sigma(p)\in J(\C)$ at certain
algebraic points $p$, where $J$ is the arithmetic group of the
approximating component. The argument comes from an earlier draft
on modular functions and semi-abelian logarithms and uses
\cite{Mon,Sch,LL}. The height estimates in
Sections~\ref{sec:pureheight} and~\ref{sec:relativeheight} are
independent of \textup{(A1)--(A3)}. In Section~\ref{sec:packet}
we apply the product formula to the graded and adjacent weight
blocks, then use the two Hodge indices $0,-1$ to treat the last
block. Section~\ref{sec:conclusion} deduces the inequality for
tensor subquotients by restricting tangent vectors.

We assume the statements from \cite{Mon,MT} specified in
\textup{(A1)--(A3)}. The Comparator statements listed in
\cite{Scope} do not include the general comparison theorem, the
period monodromy theorem or the Mumford--Tate conjecture for
abelian varieties.

\section{From an approximating component to the original germ}\label{sec:compare}

A minor that detects the differential rank at $x$ for one fixed
quotient need not detect it on the approximating components if
the quotient varies with the scale. We first prove a germ inclusion at a suitable
algebraic approximation. The packet condition below then gives
the inclusion at $x$, where we can take differentials.

\subsection{The arithmetic inputs}
Our scale $K$ is denoted by $k$ in \cite[Section~4]{Mon}.
A positive quantity is \emph{subpower} if it is bounded by
$K^{o(1)}$. A rational vector or matrix is \emph{small} if its
numerators and denominators in lowest terms are subpower.
A polynomial in a fixed number of variables has \emph{low bit size}
if its degree, number of coefficients, absolute logarithmic
coefficient heights and the degree over $\Q$ of a common coefficient
field are subpower. Thus an integer of order $K$ has low bit size
but is not small.

A \emph{packet} is a set $\mathcal P$ of complex embeddings of a
number field $F$. Its mass is $|\mathcal P|/[F:\Q]$.

Let $W/k$ be smooth, affine and irreducible, with a point $x\in W(\C)$
generic over $k$. Fix a regular function $f$ transcendental at $x$
and include it in a closed affine embedding. A marking identifies the
Betti fibers locally on a simply connected neighborhood of $x$.
We use the December versions of \cite{Mon,MT}. We choose the
sequence of scales before fixing the auxiliary degrees. All
asymptotic assertions below refer to this sequence.
\begin{enumerate}
\item[(A1)] Assume the construction in \cite[Section~4,
Lemmas~4.1 and~4.2]{Mon}. There is a sequence of scales
$K=K_\nu\to\infty$. At each scale there is a smooth geometrically
integral component $Z/E$ over a number field $E\subset\C$, mapping
to $W$, with an analytic sheet $S$ on which $f$ is submersive and
\[
 \sup_{p\in S}\|p-x\|=o(e^{-cK})\qquad(c>0).
\]
For some fixed $\gamma<1$, a polynomial of low bit size evaluated
on $S$ is either zero or of modulus at least $e^{-K^\gamma}$.
The assertion is eventual for every sequence of such polynomials.
The same bound applies to the nonzero roots in the base
polydisk formulation of \cite[Section~4]{Mon}.

A fixed spreading allows us to shrink $W$, extend the field of
definition and pass to a finite \'etale cover with a chosen lift
of $x$. Take the geometric component of the pullback containing the
lifted sheet, enlarging $E$ by bounded degree if necessary.
We use $W,x,Z,S$ also for these fixed refinements.
We retain the coarse sheet and the joining path in the same
marking for the orbit estimate.

The polynomial gap persists on this fixed cover. On a principal
open about $x$, choose a basis of the finite free algebra of the
cover. The characteristic polynomial of multiplication by a
polynomial of low bit size in the lifted coordinates has
coefficients of low bit size after clearing denominators. Indeed,
the multiplication matrices of the coordinates are fixed, and
the number of base variables is fixed. The clearing factor is
nonzero near $x$. At a point of the sheet, divide the specialized
polynomial by the largest power of its indeterminate that divides
it. The constant term now has modulus at least $e^{-K^\gamma}$
by the polynomial gap, while all coefficients have modulus at most
$\exp(K^{o(1)})$. Comparing the constant term with the other terms
at a nonzero root of modulus at most one gives the asserted gap
after increasing $\gamma$ slightly, still with $\gamma<1$.
We fix this larger exponent for the rest of the proof.

For a connected finite \'etale marking cover of this component
of degree $D'$ over $E$, the return assertion gives one closed
point $u$ and a packet for each prescribed lift of the sheet.
Every embedding of $E(u)$ in these packets extends the chosen
embedding of $E$ and takes $u$ to the specified lift. Write $H$
for the absolute logarithmic height of its image on the fixed
spread and $\delta$ for the least packet mass, with denominator
$[E(u):\Q]$. For a fixed $0<\alpha_0<1$ we have
\[
             (1+H+\log K)/\delta\le D'K^{\alpha_0}.
\]
On extending the field of the point we take all lifts of each
embedding, so the masses are unchanged.
\item[(A2)] Assume \cite[Theorems~5.2, 5.5 and 6.1,
Proposition~7.1]{Mon} for the compatibly presented systems of
\cite[Section~8.1]{Mon}. For a small integral vector the
$\Q_2$-span of its arithmetic translates has a small rational
basis. Their $\Z_2$-span has subpower index in the intersection
of this space with the completed lattice. Under the hypotheses
of the mean order estimate, the transverse filtration may be
perturbed in the ambient space by $o(e^{-cK})$ for every $c>0$
before passing to the subquotient. For the induced filtration
$F'_p$ on a quotient of dimension $q$, there are points $p$ in
the original packets such that
\[
 \limsup_{K\to\infty}\frac1q\sum_{j=1}^n\dim F'^j_p
 \le C_0 a,\qquad C_0=\frac{3-\eta_0}{2\eta_0}.
\]
Here $a$ bounds the absolute values of the weights and Hodge
indices, and $\eta_0>0$ depends only on the upper scale exponent
$\beta_+$. We also assume the fixed period orbit bound
\cite[Theorem~7.3]{Mon}.
\item[(A3)] For any finite sum of $1$-motives over a number
field or a finitely generated subfield of $\C$, assume that the
identity component of the Zariski closure of the $2$-adic Galois
image in Betti coordinates is the Mumford--Tate group over $\Q_2$
\cite[Theorem~1.2 and Corollary~6.1]{MT}. See also
\cite[Theorem~1]{Jossen} for the reduction to the abelian part.
\end{enumerate}

\subsection{The local comparison}
Let $V$ and its dual be compatibly presented systems. Choose an
algebraic de Rham frame over $k$ and a local Betti marking.
Write $C(w)$ for the horizontal Betti-to-de Rham comparison
matrix. Let $\sigma$ be an invertible matrix of regular functions
on $W$ over $k$ such that $\sigma(x)=C(x)$. Put
\[
 \Phi(w)=C(w)^{-1}\sigma(w),\qquad
 \Phi_p(w)=\Phi(p)^{-1}\Phi(w).
\]
The matrix of one-forms $\Phi^{-1}d\Phi=\sigma^{-1}\nabla\sigma$
is defined over $k$. Its rank at $x$ is its rank over $k(W)$
by genericity. Hence $\Phi$ has constant rank $\rho$ near $x$
after shrinking. All Taylor coefficients at $p$ of $\Phi_p$
in fixed local \'etale coordinates are algebraic functions of $p$,
obtained recursively by differentiating this equation. We use
$\mathcal B_p$ for its smooth local image germ at the identity.

After the fixed spreading, let $\Gamma$ be the image of the
arithmetic fundamental group of the chosen component on $V_{\Q_2}$.
A fixed level makes its Zariski closure connected. Indeed, after
trivializing the lattice
modulo four, eigenvalues of each element lie in $1+4\mathcal O$
over a finite extension of $\Q_2$. The group they generate is
torsion free by the $2$-adic logarithm. The cyclic algebraic closure
is then connected, by the character description of the semisimple
part and the one-parameter unipotent part. This places every element
in the identity component. Assume the closure is $J_{\Q_2}$ for
a rational algebraic group $J$ in the marking. Fixed refinements
do not change the connected closure on a given component.

\begin{theorem}\label{transport}
Assume \textup{(A1)--(A2)}. Suppose that at each point of the
lifted sheets the two cocharacters of the Deligne bigrading
factor through $J_\C$ and that
$J$ is cut out inside $\GL(V)$, scheme-theoretically near the identity,
by polynomials of uniformly bounded degree. Suppose also that equations
of uniformly bounded degree define $J$ set-theoretically in $\GL(V)$.
The group $J$ may vary with $K$. Call the packet for the
original marking the \emph{original packet}. The \emph{packet
condition} is that $\Phi(p)\in J(\C)$ at every point of this
packet. For sufficiently large fixed auxiliary degrees and the
associated fixed spreading, the following assertions hold for
all sufficiently large $K$ in the chosen sequence.
\begin{enumerate}
\item The degree-bounded spaces of equations of $J$ used in the proof
have small rational bases.
\item At some point $p$ of the original packet, the germ
$\mathcal B_p$ contains $(J,1)$. If the packet condition holds,
then $\Phi(W,x)$ contains $(J,1)$ and
\[
                      \Lie J_\C\subseteq\im d\Phi_x .
\]
\end{enumerate}
The first assertion is independent of the packet condition.
The auxiliary filtration is independent of $J$.
\end{theorem}

\begin{proof}
We adapt the order estimates of \cite[Sections~5--6]{Sch}
and \cite[Sections~4--6 and 8]{LL}. We use the packet condition
only to pass from the germ at $p$ to the germ at $x$.

\smallskip\noindent\emph{An order bound independent of the subgroup.}
Let $N=(\dim V)^2$. Choose $\rho$ matrix coordinates projecting the
image of $\Phi_x$ locally isomorphically to an open set and an
invertible $\rho$-minor on the source. The same choices work for
$\Phi_p$ near $x$. By freezing the remaining source coordinates
and inverting that minor we obtain $N-\rho$ graph equations for
$\mathcal B_p$. Their Taylor coefficients are regular in $p$ on
one algebraic open, since the formal inversion only divides by
powers of a fixed invertible minor.

Write $m=\dim J$ and substitute
$\exp(\sum_{i=1}^m y_i L_i)$ in these equations, for matrices $L_i$.
The ideal generated by the resulting Taylor coefficients in the
coordinate ring of this open times the affine space of the $L_i$
is finitely generated. Thus there is an integer $u_0$, uniform also
over $0\le m\le N$, such that whenever $\mathcal B_p$ does not
contain $(J,1)$, some graph equation restricts to $J$ with order
$1\le u\le u_0$. Here we substitute a basis of $\Lie J_\C$.
In particular, $u_0$ is uniform in the choice of Lie algebra basis.

\smallskip\noindent\emph{The polynomial space.}
Choose the exponents so that
\[
 \alpha_0<\alpha<1,\qquad
 \max\{\gamma,7/10,(1+\alpha)/2\}<\beta_-<\beta_+<1 .
\]
For fixed positive integers $d,n$, let $A_d$ be the space of
polynomials of degree at most $d$ on $\End(V)$, with action
$R(g)a(B)=a(g^{-1}B)$. The column indices are constant, so we have
$A_d=\bigoplus_{i=0}^d\operatorname{Sym}^i((V^\vee)^{\oplus\dim V})$. Its comparison is $R(C)$.
Take a common fixed spreading for all the systems, including
the Hodge comparison for a Tate twist of $A_d$ with nonnegative
Hodge indices, as required for the orbit estimate on $A_d^\vee$.
A Tate twist multiplies each translate by a $2$-adic unit and
preserves the orbit lattice. Form $\Gamma$ on this spreading.
Use the integral monomial lattice, saturated sublattices and
their quotient lattices.

Let $I_d$ be the kernel of restriction to $J$, $Q_d=A_d/I_d$ and
$q=\dim Q_d$. Evaluation $e$ at the identity is integral. Its translates
$eR(g)$ evaluate at $g^{-1}$ for $g\in\Gamma$. By Zariski
density their common kernel is $I_d\otimes\Q_2$. The intersection
of their $\Q_2$-span with the completed dual lattice is the
completed dual of the quotient lattice of $Q_d$. The orbit
estimate of \textup{(A2)} gives the subpower index in this
lattice. Taking the annihilator by elimination in fixed dimension
gives a small rational basis of $I_d$. Intersecting with $A_{d'}$
gives the same assertion for $d'\le d$.
The Hodge action preserves $I_d$ by left translations. A transcendence
basis chosen among the matrix entries on $J$ gives
\begin{equation}\label{qd}
                     q\ge \binom{d+m}{m}.
\end{equation}

\smallskip\noindent\emph{The flag and the quotient.}
Let $\mathcal T$ consist of the monomials of degree $<n$ in the
chosen \'etale coordinates, including $1$. Form
\[
 U=A_d\oplus A_d^{\mathcal T},\qquad
 P_0=I_d\oplus I_d^{\mathcal T}\subset
 P_1=A_d\oplus I_d^{\mathcal T}\subset U.
\]
Thus $P_1/P_0=Q_d$. In the $R(\sigma)$ frame take the row
$a(1)+\sum_T T(w)a_T(1)$. Its $j$th filtration step consists
of vectors whose horizontal extensions vanish under this row
to order at least $j$ at $p$, for $1\le j\le n$. Step zero is
$U$ and step $n+1$ is zero. We take jets on $W$ and pull the
resulting filtration back to each component. The defining rows
are algebraic covariant derivatives. Taking the $a_T$ constant
and translating the monomials gives all jets of orders $<j$
for $j\le n$, so the steps are subbundles.
Differentiating the vanishing against the rows through order $j-2$
gives Griffiths transversality.

Pull the filtration back to Betti coordinates by $R(C(p))$.
As permitted in \cite[Proposition~7.1]{Mon}, replace this
pullback by the one under $R(\sigma(p))$ on all of $U$ before
taking intersections and quotients. Since $\sigma(x)=C(x)$,
the change of frame is $I+o(e^{-cK})$ for every fixed $c>0$
by \textup{(A1)}. Parallel transport in the $R(\sigma)$ frame is
$R(\Phi(w)^{-1}\Phi(p))$. Consequently the induced step $F'^j_p$
on $Q_d$ consists of classes with a representative $a$ satisfying
\begin{equation}\label{jet}
 a(\Phi_p(w))+\sum_{T\in\mathcal T}T(w)a_T(\Phi_p(w))
             \in\mathfrak m_p^j,\qquad a_T\in I_{d,\C}.
\end{equation}
Here $\mathfrak m_p$ is the maximal ideal of $\mathcal O_{W^{\rm an},p}$.
In particular $e$ kills $F'^1_p$ at every receiving point.

\smallskip\noindent\emph{Bounds for the two frames.}
The saturated chain is arithmetic and consists of sub-mixed Hodge
structures. Minors and integer row operations in fixed dimension
give small adapted lattice bases, first on the saturated successive
quotients and then by lifting. For example a primitive vector can
be completed by successive two-entry B\'ezout operations.
The same argument applies to intersections with the weight
filtration.

Choose a frame adapted to the replaced flag and the chain.
Its matrix and inverse can be bounded by $\exp(O(K^\gamma))$.
Indeed, the intersection ranks and complements are determined
by finitely many minors of algebraic jets and small rational
matrices. After clearing denominators, \textup{(A1)} bounds
the nonzero minors from below. At each intersection of steps
of the two filtrations, lift a basis modulo the sum of the two
next intersections. These lifts give the desired frame.

For the Hodge flag use a separate frame from Deligne's
bigrading in each marked fiber.
Orthonormal bases within its summands can be adapted to the chain.
The ambient splitting is continuous near $x$, so the frames and
inverses are bounded uniformly in the varying subspaces.
By taking minors choose a small rational basis adapted to both
the weights and the chain. The transition from this basis to
the Hodge frame and its inverse preserve the weight filtration.
Rescaling columns of weight $b$ in both bases by $K^{-b/2}$
multiplies an entry in a row of weight $b'\le b$ by
$K^{(b'-b)/2}$. Thus the two matrices still have subpower
entries. On each successive quotient of the chain, pass from
the induced rational basis to a small weight-adapted lattice
basis. The same calculation applies in both directions.
The weights and Hodge indices on $U$ are bounded in absolute
value by $c_Vd$, independently of $n$.

Choose $\gamma_i\in\Gamma$ and write $g_i$ for the induced
actions on $U$ and $Q_d$ so that the $q$ rows $e_i=e g_i$
form a basis of the orbit module. Such translates exist by
reduction modulo twice the module and Nakayama's lemma.
For $r_0=\dim U$ mark the lattice to depth
$\ell=\lfloor\epsilon\log_2 K\rfloor$ with
$0<\epsilon r_0^2<\alpha-\alpha_0$. The connected orbit cover
has degree at most $2^{\ell r_0^2}\le K^{\epsilon r_0^2}$.
Apply \textup{(A1)} to obtain the original packet and at most
$q$ further packets at a single closed point, with
$(1+H+\log K)/\delta\le K^\alpha$.

The arithmetic action preserves the chain at every depth.
For a block of $j\le\ell$ digits, the transport $h$ to the packet
with marking $g_i$ satisfies $h\equiv g_i\bmod 2^j$.
Saturation gives the same congruence on the quotient lattice,
so $e_i h^{-1}\equiv e_i g_i^{-1}=e\bmod 2^j$.
In the receiving marking the rational row $e$ kills the first
positive step by \eqref{jet}. Hence \cite[Proposition~7.1]{Mon} gives points
$p$ in the original packets with
\begin{equation}\label{mean}
 \limsup_{K\to\infty}q^{-1}\sum_{j=1}^n\dim F'^j_p\le C_0 c_V d .
\end{equation}

\smallskip\noindent\emph{Codimension of the vanishing filtration.}
Take $d$ at least the uniform degree of local defining equations.
If inclusion fails, $m\ge1$. The local ring of $J$ at $1$ is smooth
of dimension $m$. The extra graph equation of order $u$ cuts the
space of scalar jets of orders $<j$ to dimension at most
\[
 \binom{m+j-1}{m}-\binom{m+\max(j-u,0)-1}{m}
 \le u_0\binom{m+j-2}{m-1}.
\]
Indeed its initial form is a nonzero divisor in the associated
graded polynomial ring. Consider restriction from $Q_{d,\C}$
to the local ring of $J\cap\mathcal B_p$ modulo the $j$th
power of its maximal ideal. A representative $a$ of a class in
the kernel restricts on $\mathcal B_p$, modulo order $j$, to
a sum of local multiples of equations in $I_{d,\C}$, since
these generate the ideal of $J$ at $1$. Pull back the multipliers
by $\Phi_p$ and expand their negatives to order $<j$ in the
monomials of $\mathcal T$. Grouping terms by monomial gives
$a_T\in I_{d,\C}$ in \eqref{jet}. Thus the kernel is contained
in $F'^j_p$, and the displayed bound applies to
$\operatorname{codim} F'^j_p$.

Choose an integer $L>2C_0c_V$ and set $n=Ld$. By \eqref{qd}
the ratio of the codimension bound to $q$ is $O(d^{-1})$
uniformly for $j\le Ld$ and $1\le m\le N$. Fix $d$ large
enough that this ratio is less than $1/2$. If inclusion
failed throughout the original packet for infinitely many
scales, pass to that subsequence, with $q$ constant after
further extraction. The mean order would be at least $Ld/2$,
contrary to \eqref{mean}.

\smallskip\noindent\emph{Returning to $x$.}
Use a single embedded image chart for $\Phi$ near $x$. If
$g=\Phi(p)\in J$, the image contains the germ of $J$ at $g$.
To transport it to $1$ uniformly, let $D$ bound the degrees of the
global equations. For $g$ sufficiently near $1$, $Y=\log g$ lies
in $\Lie J_\C$. In fact on polynomials of degree at most $D$ the
operator $R(g)$ preserves $I_D$, so its convergent logarithm
$dR(Y)$ preserves $I_D$. Exponentiating shows $\exp(tY)\in J$
for all $t$, by evaluation at $1$. The neighborhood needed depends
only on $D$ and the matrix size. The path $\exp(tY)$,
$0\le t\le1$, stays in the chosen chart for large $K$. The local
defining functions of the image vanish on $J$ near $g$ and hence
along the connected open piece of $J$ containing this path.
This proves the asserted germ inclusion and its tangent consequence.
\end{proof}

\begin{theorem}\label{mttransport}
In the situation of Theorem~\ref{transport}, suppose that the
packet condition holds at all sufficiently large scales. Then
\[
  \Lie\MT(V_x)_\C\subseteq\im d\Phi_x,\qquad
  \dim W\ge\operatorname{rank}d\Phi_x\ge\dim\MT(V_x).
\]
\end{theorem}
\begin{proof}
In the fixed Betti coordinates put $\Theta=\Phi^{-1}d\Phi$.
The subspace
\[
 \mathfrak a=\{v\in\mathfrak{gl}(V_\Q):v\in\im\Theta_x\}
\]
is a Lie algebra. For $v\in\mathfrak a$, the algebraic linear system
$\Theta(D)=v$ has a solution over $k(W)$ since it has a solution
at the generic point $x$. Choose such rational vector fields $D,E$
for $v,w\in\mathfrak a$. The Maurer--Cartan identity
$d\Theta+\Theta\wedge\Theta=0$ gives $\Theta([D,E])=[v,w]$.
All these fields are regular at $x$ by genericity. Also
$\Theta_x=d\Phi_x$.

Let $J_*$ be the algebraic group generated over $\Q$ by the
connected groups $J$ furnished by Theorem~\ref{transport} along
the tail of the sequence. Its Lie algebra lies in $\mathfrak a$.
Indeed the Lie algebra generated by the $\Lie J$ is stable under
each $\operatorname{Ad}(J)$ by connectedness. A finite product
of the groups has dense image in $J_*$. Indeed, choose a
product whose closure has maximal dimension. Multiplication on
either side by any connected factor leaves this irreducible
closure unchanged. In characteristic zero the product map has
surjective differential at some point. After translation to the
identity its image is a sum of conjugates of the $\Lie J$ by
partial products. Each conjugate belongs to the Lie algebra
they generate, which is contained in $\mathfrak a$.

Each marked fiber at the selected points $p\to x$ has its Deligne
bigrading action in $(J_*)_\C$. For fixed Hodge numbers these
actions vary continuously in the marking, by the formula for
Deligne's splitting of a mixed Hodge structure. The limiting
action at $x$ belongs to the same closed group. The smallest
rational algebraic group containing this action is $\MT(V_x)$,
since a rational subspace of a tensor construction is a sub-mixed
Hodge structure precisely when its complexification is stable
under the bigrading.
\end{proof}

\subsection{Path realizations and fixed periods}\label{sec:real}
Let $M=[\Z\to G]$ with $1\mapsto R$, where $G$ is semi-abelian.
For $R\ne0$ the Betti realization is $H_1(G,\{0,R\};\Q)$.
It is an extension of $\Q(0)$ by $H_1(G,\Q)$. A path from $0$
to $R$ lifts $1$ for the boundary convention $[R]-[0]$.
In a family we shrink the base so that these sections are
disjoint. If $\dim G>1$, blowing up the two sections and taking
the union of their exceptional divisors gives a smooth divisor
pair. Proper excision identifies relative cohomology in the
three realizations. In dimension one the marked set is already
a smooth divisor. A zero endpoint gives a split extension.
\par
For the arithmetic comparison, take $R\ne0$ and $m=2^a$. Write
\[
 D_m=M[m]=
 \{(d,Q)\in\Z\times G\mid mQ=dR\}/\langle(m,R)\rangle
\]
on geometric fibers \cite[Section~1.4]{Jossen}. Push out the
$G[m]$-torsor $[m]\colon G\to G$ along
$\iota\colon t\mapsto[(0,t)]\in D_m$. In the resulting torsor
write $[Q+t,c]=[Q,c+\iota(t)]$. Its sections at $0$ and $R$ are
$[0,0]$ and $[Q,-[(1,Q)]]$ with $mQ=R$. The latter is independent
of $Q$, so both sections are defined over the base. This torsor
with its two sections defines a relative \'etale cohomology class
with coefficients in $D_m$. Evaluation and finite-coefficient
comparison give a map
\[
 H_1(G,\{0,R\};\Z/m)\longrightarrow D_m .
\]
A path from $0$ to $R$ maps to $[(1,Q)]$, where $Q$ is the
endpoint of its lift under $[m]$ starting at $0$. On absolute
homology this is the usual identification with $G[m]$, and on
the boundary quotient it is the identity of $\Z/m$. Hence the
map is an isomorphism. Its construction commutes with base change
and with the transition $[(d,Q)]\mapsto[(d,2Q)]$ from level $2m$
to $m$. Passing to the inverse limit gives the arithmetic
$2$-adic realization.

For several marked points we take the direct sum of the path
extensions and push out along addition on the copies of
$H_1(G)$. If $G$ is an extension of an abelian variety of
dimension $g$ by a torus of rank $t$, then after a fixed
spreading $\det H_1(G)=\Q(g+t)$ by the weight filtration and a
polarization. The path extension has the same determinant.
Exterior powers and Tate twists therefore give the dual systems
required in Section~\ref{sec:compare}.

Let $M^\natural$ be the group part of the universal vector
extension of $M$ and $\widetilde R$ the canonical lift of $1$.
For $R\ne0$ the vector torsor $M^\natural\to G$ identifies
the relative cohomology of the pairs with marked points
$0,\widetilde R$ and $0,R$ by homotopy invariance and the exact
sequences of the pairs. An invariant differential $\omega$ on
$M^\natural$ defines the relative de Rham class $(\omega,0)$
upstairs. This map from $(\Lie M^\natural)^\vee$ is algebraic
in the family and is an isomorphism on each fiber by
\cite[Appendix~C]{HW}. Integration along a lifted path gives
the horizontal comparison of the pair. In these coordinates the
Betti-to-de Rham comparison sends a path to the logarithm of
$\widetilde R$ in the branch specified by the path
\cite[Section~10.1]{Deligne}, \cite[Section~8.1.4]{HW}.
Choosing an algebraic lift of $R$ to $G^\natural$ splits the
de Rham sequence as vector spaces. Projection to $\Lie G$ gives
the ordinary logarithm, with kernel $F^0$ on the realization.
These identifications commute with addition and pushout.

For a fixed finite system $M$ of $1$-motives over $k$, let $P$
be its comparison and $H=\MT(M)$. Then, using (A2)--(A3),
\begin{equation}\label{fixed}
  \overline{\{P\}}^{\,\mathrm{Zar},k}_{\C}=P H_\C,
  \qquad \trdeg_k k(P)=\dim H.
\end{equation}
The left side denotes the base change of the $k$-Zariski closure
in the space of isomorphisms. By \cite[Theorem~1.2.1]{Andre}
the motivic group is $H$, so the comparison torsor gives the
inclusion in $P H_\C$. By \textup{(A2)--(A3)} the $k$-locus
of $P^{-1}$ contains $H_\C P^{-1}$ after base change.
Inversion gives the reverse inclusion in \eqref{fixed}.

For a varying $1$-motive, a complex point of $Z/E$ generic over
$k$ embeds $E(Z)$ into $\C$ over $E$. This field is finitely
generated over $\Q$. Its absolute Galois group surjects onto
$\pi_1^{\rm \acute et}(Z)$ since $Z$ is normal and integral.
Thus \textup{(A3)} identifies the connected arithmetic monodromy
group with the Mumford--Tate group at this point after extension
to $\Q_2$. Such points are dense in each sheet since $k$ is
countable and the sheet is analytically open in its component.

\section{Heights of Hodge tensors in a moving abelian variety}
\label{sec:pureheight}

Let $W$ be a smooth irreducible affine variety over
$\overline{\mathbf Q}$, with fixed closed affine coordinates $w$.
Write $h(w)$ for the absolute logarithmic height of $[1:w]$ and
use the same convention for arrays of coefficients. Let $A/W$ be
a polarized abelian scheme of positive relative dimension, and put
$V=H^1(A/W)$ in each realization. Fix a tensor construction $T$ made
from finite sums of tensor products of $V$, $V^\vee$ and Tate objects.
Use the integral Betti lattices and the tensor product polarizations,
taking orthogonal sums within each weight. Fix algebraic frames on
the base, shrinking to an affine open if needed. We include the
coordinates of the open in $w$. All constants below are independent
of the field degree of the point.

\begin{theorem}\label{pureheight}
At $y\in W(\overline{\mathbf Q})$ let $t$ be an integral Betti
tensor of type $(0,0)$ in $T_y$. Its de Rham realization $t_{\rm dR}$
has algebraic coordinates and
\begin{equation}\label{eq:pureheight}
 h(t_{\rm dR})\le c\bigl(1+h(w(y))+\log(1+\|t\|_{\rm Hod})\bigr).
\end{equation}
Here the Hodge norm is taken at the given complex embedding.
In any local integral marking with fixed polarization matrix,
$\|t\|_{\rm Hod}$ on these tensors is bounded above by a constant
times the maximum absolute Betti coefficient. For a rational
tensor $t$ with $Dt$ integral, $D\in\Z_{>0}$, add $\log D$
to the terms inside the parentheses in \eqref{eq:pureheight}.
\end{theorem}

\noindent\textit{Proof of Theorem~\ref{pureheight}.}
At places of bad reduction we control denominators by the
de Rham lattice of a stable curve. The bound is uniform in the
ramification index.

\subsection{Realizations and conjugation}

The theorem of Deligne on absolute Hodge classes
\cite[Proposition~2.9 and Main Theorem~2.11]{PHDeligne}
gives the algebraicity assertion
and compatibility of the conjugate Betti, de Rham and all
\'etale realizations. To apply the theorem to tensor powers, identify
duals using a polarization and use K\"unneth components on powers of
the abelian variety. One first works over an algebraically closed
subfield of $\mathbf C$ of finite transcendence degree containing
the de Rham coordinates. Theorem~2.11 there gives absoluteness and
Proposition~2.9(a) descends the class to $\overline{\mathbf Q}$.
In particular the rational number
$\|t\|_{\rm Hod}^2$ is the value of the weight-zero polarization
on $(t,t)$, since the Weil operator fixes $t$. This number is the
same at all conjugate embeddings, where the tensor is again of
type $(0,0)$. In a marking as in the statement the quadratic form
has fixed coefficients. These observations give the asserted bound
by the Betti coefficients.

At every prime $p$ the $B_{\rm dR}$ comparison identifies the
\'etale tensor with $t_{\rm dR}$, as in Blasius
\cite[Theorem~0.3]{PHBlasius}. For compatibility with the
comparison in \cite{PHCK}, we use motivated cycles. By Andr\'e
\cite[Theorem~0.6.2]{PHAndre}, Hodge classes on abelian
varieties are motivated. When the variety is defined over
$\overline{\mathbf Q}$ the auxiliary smooth projective varieties,
polarizations and algebraic cycles in a motivated expression can
be taken over $\overline{\mathbf Q}$. Indeed spread the data over
a smooth connected base over $\overline{\mathbf Q}$, making the
cycles flat after shrinking. Their classes, the Lefschetz operators
and their inverses in the Lefschetz decomposition are horizontal.
The resulting class on the constant variety is constant, so one can
specialize at an algebraic point. The comparison of
\cite[(6.7.2) and the following paragraph]{PHCK} agrees with
Scholze's comparison. It respects cup products, algebraic classes
and pushforwards by \cite[Section 11, especially Corollaries~11.3
and~11.4]{PHIIK}. It therefore respects the inverse Lefschetz
isomorphisms too, giving the asserted compatibility for the
motivated expression. All auxiliary data may be defined after
a finite extension. The normalized height is unchanged by this
extension.

\subsection{An integral comparison for tensors on curves}

Let $L$ be a finite extension of $\mathbf Q_p$, let
$C=\widehat{\overline L}$, and write $\mathcal O_L,\mathcal O_C$
for their integer rings. Let $X/L$ be a smooth proper geometrically
connected curve with a stable model $\mathcal X/\mathcal O_L$.
Put
\begin{align*}
 U&=H^1_{\mathrm{\acute et}}(X_{\overline L},\mathbf Z_p),\qquad
 D_X=H^1_{\rm dR}(X/L),\\
 E_{\mathcal X}&=\mathbf H^1(\mathcal X,
        [\mathcal O_{\mathcal X}\longrightarrow
                   \omega_{\mathcal X/\mathcal O_L}]).
\end{align*}
Here $\omega$ is the relative dualizing sheaf and the arrow is
the relative differential followed by the canonical map to $\omega$.
For a module $M$ put $P_b(M)=\operatorname{End}(M^{\otimes b})$.

\begin{lemma}\label{lem:phintegral}
Suppose $u\in P_b(U)$ and $v\in P_b(D_X)$ correspond under
$B_{\rm dR}$ comparison. Then $v$ preserves
$E_{\mathcal X}^{\otimes b}$.
\end{lemma}

\begin{proof}
At a node, \'etale locally the equation is $xy=a$ with
$0\ne a\in\mathfrak m_L$. Relative logarithmic differentials
for the special-fiber log structures have generator
$d\log x=-d\log y$, which also generates $\omega$ by the
hypersurface residue description. The differentials of $x$ and $y$
are $x$ and $-y$ times this generator. This identifies the displayed
complex with the relative log de Rham complex, including at nodes
of thickness greater than one. Cohomology and base change and
relative duality give free cohomology for $\mathcal O$ and $\omega$.
The maps induced by $d$ vanish in degrees zero and one, as they
vanish over $L$ by Hodge--de Rham degeneration and the targets
are torsion free. Consequently $H^1_{\log{\rm dR}}$ and
$H^2_{\log{\rm dR}}$ are free. The formal completion thus satisfies
the hypotheses of \cite[Theorem~8.7, including (8.7.1)]{PHCK},
which allows any nonzero nonunit $a$.

Under the equivalence of Fargues in
\cite[Sections~8.2--8.5]{PHCK}, the pair attached to the curve is
\[
    (U,\Xi),\qquad
    \Xi=D_X\otimes_L B_{\rm dR}^+
       \subset U\otimes_{\mathbf Z_p} B_{\rm dR}
\]
via comparison. Write $M$ for its finite free Breuil--Kisin--Fargues
module over $A_{\inf}$. The equivalence on finite free objects
respects tensor products integrally. In fact, with
$R=W(C^\flat)$, the canonical Frobenius trivialization
$M\otimes_{A_{\inf}}R=U\otimes_{\mathbf Z_p}R$
of \cite[Section~8.2]{PHCK} induces the trivialization for
$M^{\otimes b}$. Since $R^{\varphi=1}=\mathbf Z_p$, its fixed
module is $U^{\otimes b}$. The same identification gives the
tensor power of the comparison over $A_{\inf}[1/\mu]$.
Under the induced comparison over $B_{\rm dR}$ the lattice
$M^{\otimes b}\otimes_{A_{\inf}} B_{\rm dR}^+$ is
$\Xi^{\otimes b}$. The same identifications respect the unit,
permutations and duals.

Now $u$ preserves $\Xi^{\otimes b}$ because there it acts by
$v\otimes 1$. By full faithfulness, applied even after forgetting
the Galois action, $u$ lifts to an endomorphism of $M^{\otimes b}$.
Reduction by $\theta:A_{\inf}\to\mathcal O_C$ gives an integral
endomorphism which on $D_X^{\otimes b}\otimes_L C$ is $v\otimes 1$,
as is seen by reducing $\Xi^{\otimes b}$ modulo the maximal ideal
of $B_{\rm dR}^+$. The last display in the proof of
\cite[Theorem~8.7]{PHCK}, together with (8.7.4), identifies
\[
 M\otimes_{A_{\inf},\theta}\mathcal O_C
       =E_{\mathcal X}\otimes_{\mathcal O_L}\mathcal O_C
       \quad\text{inside }D_X\otimes_L C.
\]
Taking tensor powers of this lattice equality shows that the
entries of $v$ in an $\mathcal O_L$-basis of
$E_{\mathcal X}^{\otimes b}$ belong to
$L\cap\mathcal O_C=\mathcal O_L$.
\end{proof}

\subsection{Finite places and a uniform change of frame}

We first reduce to the balanced powers $P_b(V)$.
Only weight-zero summands contribute. The polarization gives a split
surjection $V\otimes V\to\mathbf Q(-1)$ over $\mathbf Q$,
with section given by the inverse pairing normalized by its
contraction. Dualizing gives a split realization of $\mathbf Q(1)$
in $(V^\vee)^{\otimes2}$. After these replacements the numbers of
$V$ and $V^\vee$ factors agree. Thus each summand is a retract of
$P_b(V)$ in all realizations. The inclusion and retraction have
fixed denominators on the integral Betti local systems, and regular
de Rham matrices after a fixed shrinking. Arbitrary fixed changes
of algebraic frame have the same regularity on an affine open.

By Bertini over the function field and spreading, on such an open
there is a smooth family of geometrically connected curves $X/W$
cut out by ample hypersurfaces in $A\times_W A$. Their genus $g$
is at least two by adjunction. Projection to the first factor and
weak Lefschetz give an injection $i:V\to H^1(X/W)$.
The restriction of the cup pairing to its image is nondegenerate,
since it polarizes a sub-Hodge structure. Pairing against the
image and inverting this restricted pairing give a retraction $r$.
This construction uses the same pairings and maps in each
realization. It has regular de Rham entries after shrinking
and a fixed integral denominator on the Betti lattices, as the
matrices are maps of rational local systems. \'Etale comparison
with Betti cohomology gives the same denominator simultaneously
at all primes.

Consequently it suffices at finite places to treat an integral
tensor in $P_b(H^1(X_y))$ whose de Rham realization is compatible
with $B_{\rm dR}$ comparison. Indeed, we apply this case to a
fixed integer multiple of $i^{\otimes b} t r^{\otimes b}$ after
the balanced reduction and recover the original tensor by the
retractions. At a finite place over $p$, choose a finite local
extension supporting a stable model and containing the de Rham
coefficients. The \'etale tensor is integral by Betti comparison,
also for any conjugate. Lemma~\ref{lem:phintegral} gives integral
de Rham coefficients in a basis of the stable lattice.

We compare that basis with a fixed algebraic frame. On the proper
smooth Deligne--Mumford stack $\overline{\mathcal M}_g$ over
$\mathbf Z$ with universal curve $\pi$ consider
\[
 \mathcal E=\mathbf R^1\pi_*[\mathcal O\xrightarrow{d}\omega_\pi].
\]
The stack has finite diagonal and a finite collection of affine
\'etale charts covering it
\cite[Tags 0E9C and 0E73]{PHStacks}. The complex is taken over
the inverse image of the base structure sheaf. Its cohomology
in degree one is a vector bundle commuting with base change.
Indeed, the direct images of $\mathcal O$ and $\omega_\pi$ are
locally free and commute with base change by cohomology and
base change and relative duality. The maps induced by $d$ are
zero on the dense smooth-curve locus in characteristic zero,
hence on the smooth charts over $\mathbf Z$. The resulting short
exact sequence with ends $\pi_*\omega_\pi$ and $R^1\pi_*\mathcal O$
gives the assertion also after arbitrary base change.

Choose the charts $U_j=\operatorname{Spec} R_j$ to trivialize
$\mathcal E$. Descend $W$, the family and frames to a number
field $F$. The space of isomorphisms of the two stable curves over
$W_F\times_{\mathbf Z} U_j$ is finite over that affine scheme by
the finite diagonal. Both directions of the change of frame on
this isomorphism space have regular entries, so each entry satisfies
a fixed monic equation over $F[W_F]\otimes_{\mathbf Z} R_j$.
For every finite place, after a further finite local extension,
the stable model lifts to one of the charts, by lifting a point
on the closed fiber through the \'etale atlas. Its chart coordinates
are integral, and the generic isomorphism supplies a point of
the isomorphism space. Thus all the frame entries $a$ satisfy
\begin{equation}\label{eq:phfinite}
 |a|_v\le |N|_v^{-1}\max(1,\|w(y)\|_v)^m
\end{equation}
for one integer $N>0$ and one exponent $m$. Indeed clear the
denominators of the coefficients of the finitely many monic
equations, expressed as polynomials in $w$ with coefficients
in $F\otimes R_j$, then use the nonarchimedean bound for
a root of a monic polynomial. The same estimate, with enlarged
$N,m$, applies to the fixed regular maps used in the reductions
and to the recovered de Rham coefficients. We normalize absolute
values to extend those on $\mathbf Q$. Summing with local degree
weights gives a finite-place contribution $O(1+h(w(y)))$.

If a reduction requires shrinking the original base, apply
Noetherian induction to its complement. This gives finitely
many smooth locally closed affine strata. On principal opens
in the closure of a stratum the extra coordinates are quotients
of fixed polynomials in $w$. Their heights are $O(1+h(w(y)))$,
so the maximum of the finitely many constants suffices.

\subsection{Archimedean places}

We bound the norm of the map from the Hodge metric to the chosen
de Rham coordinates by a fixed power of $1+\|w\|$. Work with any
of the finitely many conjugates of the family over $F$. Resolve
the projective closure in the coordinates $[1:w]$, leaving $W$
unchanged and making the divisor at infinity have simple normal
crossings. In finitely many smaller coordinate polydisks the
boundary is $z_1\cdots z_s=0$. On sectors with bounded arguments,
the change from a flat frame to the chosen algebraic frame has
entries bounded by $c\prod_{i\le s}|z_i|^{-m}$, by regularity
of Gauss--Manin and moderate growth of horizontal sections
\cite[Chapter~II, Section 4 and Theorem~7.9]{PHRegular}.
The algebraic frame and its inverse are meromorphic at the boundary.

In the flat frame both the Hodge metric and its inverse grow
at most as fixed powers of
$\prod_{i\le s}(1+|\log |z_i||)$. In weight one the lifted period
map goes from a product of disks and universal covers of punctured
disks to Siegel space. Its differential has uniformly bounded norm
for the product Poincar\'e metric and an invariant metric on Siegel
space. Indeed move the source and target points to the origins of
bounded realizations by automorphisms and use the Cauchy estimate.
The differential of $\log\|v\|_{\rm Hod}$ on Siegel space, with
$v$ a fixed nonzero flat vector, is uniformly bounded in the
invariant metric, independently of $v$. Transitivity reduces this
to the compact unit sphere at one point. Integrating on radial and
bounded-angle paths from a fixed interior point in a sector costs
at most
\[
  c\left(1+\sum_{i\le s}\log(1+|\log |z_i||)\right)
\]
by the formula for the punctured-disk Poincar\'e metric. Exponentiating
gives the two metric bounds. They pass to duals, fixed tensor powers
and sums. Tate factors give constant norms.

The pullback of the hyperplane at infinity has positive multiplicity
on each boundary component. In a smaller chart its defining section
has projective norm comparable both to
$\prod_{i\le s}|z_i|^{a_i}$ with $a_i>0$ and to
$(1+\|w\|)^{-1}$. Combining the estimates and increasing the
exponent therefore gives at every archimedean embedding $\tau$
\[
  \|\tau(t_{\rm dR})\|
  \le c(1+\|\tau(w(y))\|)^m\|t\|_{\rm Hod}.
\]
The Hodge norm on the right is independent of $\tau$ by
absoluteness and the polarization pairing. Taking normalized
logarithmic sums and using the finite-place bound gives
\eqref{eq:pureheight}. For $Dt$ integral use
$\log(1+\|Dt\|_{\rm Hod})\le\log D+\log(1+\|t\|_{\rm Hod})$
and $h(t_{\rm dR})\le h((Dt)_{\rm dR})+\log D$.
\qed

\section{Heights of maps with a lattice part}\label{sec:relativeheight}

For a marked point $Q$ the canonical height of $nQ$ is
$n^2\widehat h(Q)$. In a relation among marked points we need
only the height of the difference of the lifts in the vector
kernel. Local sections with bounded addition error give a bound
logarithmic in the coefficients of the relation.

Fix a locally closed base in projective space over $\overline{\Q}$.
Write $h(b)$ for the absolute logarithmic height of a point $b$
and $h(U)$ for the height of the entries of a matrix $U$ with
an initial coordinate $1$. We use fixed algebraic frames on
finitely many charts.

We may work on a finite stratification by smooth integral affine
varieties. Indeed, at the generic point of each irreducible
component choose projective embeddings of the abelian varieties
in question. The embeddings spread out over a dense smooth
affine open on which we can also trivialize the vector bundles.
Apply Noetherian induction to the complement. After a finite
refinement, the new coordinates and the entries of the fixed
changes of frame are quotients of homogeneous forms of equal
degrees. Their heights are $O(1+h(b))$ by the usual height
inequalities. We take the maximum of the constants over the
finitely many strata.

\begin{lemma}\label{lem:liftrelations}
Let $A,B$ be abelian schemes, with extensions by vector groups
\[
\begin{gathered}
 0\longrightarrow V_A\longrightarrow E_A\longrightarrow A\longrightarrow0,\\
 0\longrightarrow V_B\longrightarrow E_B\longrightarrow B\longrightarrow0.
\end{gathered}
\]
Fix algebraic sections $\widetilde P_i$ of $E_A$ and
$\widetilde Q_j$ of $E_B$ over the base, projecting to $P_i,Q_j$.
At an algebraic point $b$ let $F:E_{A,b}\to E_{B,b}$ be a
homomorphism of algebraic groups over $\overline{\Q}$ inducing
$f:A_b\to B_b$ and $L:V_{A,b}\to V_{B,b}$.
Suppose an integer matrix $N=(n_{ji})$ satisfies
$f(P_i)=\sum_j n_{ji}Q_j$ on this fiber. Form the matrix $\Delta$
with columns
\[
 \Delta_i=\sum_j n_{ji}\widetilde Q_j-F(\widetilde P_i)\in V_{B,b}.
\]
Then
\[
 h(\Delta)\ll 1+h(b)+h(L)+\log(2+\|N\|_\infty),
\]
where the norm is the maximum absolute entry. An empty matrix
has norm and height zero, and an empty sum denotes the identity
of the group. The constant depends only on the fixed families,
frames and sections.
\end{lemma}

\begin{proof}
Choose a number field $K$ of definition of all data on the fiber,
including $F$. At each place $v$ use the usual absolute value
extending that on $\Q$, and the maximum norm on vectors over the
completed algebraic closure $\C_v$. Write $d_v=[K_v:\Q_v]/[K:\Q]$,
using the place below $v$ on $\Q$, and let $\epsilon_v$ be $1$ at
infinite places and $0$ elsewhere.

Use the projective embeddings of $A$ and $B$ on a fixed stratum.
On each standard affine coordinate patch of $A$ the vector torsor
$E_A$ has an algebraic section, by vanishing of first cohomology of
a quasi-coherent sheaf on an affine scheme. Fix such a section on
each patch. For $X\in A_b(\C_v)$ use the section corresponding to a
homogeneous coordinate of maximum absolute value, breaking ties by
the first index. Denote its value by $s_A(X)$, suppressing $v$.
Use the same construction for $B$. There are numbers $C_v\ge1$ with
\begin{equation}\label{eq:localsection}
 \sum_v d_v\log C_v\ll 1+h(b)
\end{equation}
bounding the norms of $\widetilde P_i-s_A(P_i)$,
$\widetilde Q_j-s_B(Q_j)$ and of both addition errors
\[
 \begin{aligned}
 c_A(X,Y)&=s_A(X)+s_A(Y)-s_A(X+Y),\\
 c_B(X',Y')&=s_B(X')+s_B(Y')-s_B(X'+Y')
 \end{aligned}
\]
for all inputs in the respective groups.

Indeed the graph of addition is closed in $A^3$ over the base.
On a product of three standard affine patches it is therefore
closed affine. The difference formed with the three corresponding
algebraic sections is a regular map on this graph to the vector
group. Its coordinates are polynomials in the normalized coordinates
of the three points with coefficients regular on the affine base.
For the selected patches each normalized coordinate has absolute
value at most one. The identical argument on the graph of each
marked section bounds its difference from the chosen lift.
Take the maximum of $1$ and the absolute values at $b$ of the
coefficients of these finitely many polynomials. At infinite
places multiply by the largest number of terms. This gives
\eqref{eq:localsection}.

Consider now
\[
 D(X)=F(s_A(X))-s_B(fX)\in V_{B,b}(\C_v).
\]
For fixed $F,b,v$ the polynomial argument on the closed graph
of $f$ in each pair of patches shows that $D$ is bounded on
$A_b(\C_v)$. To replace this bound by one depending on $F$
only through $L$, use
\[
 D(X)+D(Y)-D(X+Y)=L c_A(X,Y)-c_B(fX,fY).
\]
The norm of the right side is at most
$E_v=c^{\epsilon_v} C_v\max(1,\|L\|_v)$ for a fixed dimension
constant $c\ge 1$. We claim $\|D(X)\|_v\le E_v$. At an infinite
place, induction gives
$\|D(mX)-mD(X)\|_v\le(m-1)E_v$ for positive integers $m$.
Divide by $m$ and use boundedness as $m\to\infty$. At $v$ above $p$,
the ultrametric inequality instead gives
$\|D(mY)-mD(Y)\|_v\le E_v$ for all $m\ge1$. For each $a$ choose
$Y_a$ with $p^aY_a=X$, possible by surjectivity of multiplication
over the algebraically closed field $\C_v$. Boundedness gives
$p^aD(Y_a)\to0$, proving the claim.

Finally write each relation as an equality of two sums with
nonnegative multiplicities, moving its negative terms to the
side containing $f(P_i)$. For a sum of $m\ge1$ terms the difference
between the sum of the section values and the section of the sum
has norm at most $\max(1,m)^{\epsilon_v}C_v$, by induction.
For the empty sum use $s_B(0)=c_B(0,0)$. The two section values at
the common sum cancel. Replacing $s_B(fP_i)$ by $F(\widetilde P_i)$
costs $D(P_i)+L(\widetilde P_i-s_A(P_i))$, and replacing the other
section values by their lifts costs the errors already bounded.
Consequently, for a fixed $c'\ge 1$,
\[
 \max(1,\|\Delta\|_v)\le
 \bigl(c'(2+\|N\|_\infty)\bigr)^{\epsilon_v}
 C_v\max(1,\|L\|_v).
\]
The weighted logarithmic sum and \eqref{eq:localsection} give the
assertion.
\end{proof}

\begin{proposition}\label{relativeheight}
Let $M=[\Z^r\to A]$ and $M'=[\Z^s\to B]$ be fixed families
with polarized abelian schemes. The standard lattice bases
specify the marked points. Use integral Betti bases adapted to
the weight filtrations, inducing these standard bases on
$\operatorname{gr}^W_0$ and fixed polarization matrices on
$\operatorname{gr}^W_{-1}$. Fix algebraic de Rham frames.
At an algebraic point $b$ let $T$ be the matrix of a rational
morphism of the Betti mixed Hodge structures and $T_{\dR}$ its
de Rham matrix. Then
\[
 h(T_{\dR})\ll 1+h(b)+h(T).
\]
\end{proposition}

\begin{proof}
First take $T$ integral. By Deligne's equivalence
\cite[Section~10.1]{Deligne} it comes from a morphism $(N,f)$ of
$1$-motives over $\C$. It descends to $\overline{\Q}$ since the
lattice map is integral and homomorphisms between abelian varieties
over an algebraically closed field are unchanged by algebraically
closed field extension. The diagonal blocks of $T$ are the
Betti map of $f$ and the matrix $N$ in the standard lattice
bases defining the marked points. Thus both blocks have
maximum entry norm at most $\|T\|_\infty$.

Write $A^\natural,B^\natural$ for the universal vector extensions
and $V_A,V_B$ for their vector kernels. Locally on the affine base
choose algebraic lifts $\widetilde P_i,\widetilde Q_j$ of the marked
points, again by triviality of vector torsors there. In these
coordinates the universal vector extension of $M$ has group part
$A^\natural\times\Ga^r$, and the $i$-th basis element maps to
$(\widetilde P_i,e_i)$. Indeed a vector extension of $M$ consists of
one of $A$ and lifts of the marked points. The first is obtained
by pushout from $A^\natural$, and the differences of the prescribed
lifts from the induced lifts determine the unique additional linear
map from $\Ga^r$. The same description applies to $M'$.

The induced map on group parts is thus
\[
 (x,t)\longmapsto \bigl(f^\natural(x)+\Delta t,Nt\bigr),
 \qquad
 \Delta_i=\sum_j n_{ji}\widetilde Q_j-f^\natural(\widetilde P_i).
\]
Indeed, the first coordinate of the image of
$(\widetilde P_i,e_i)$ must be $\sum_j n_{ji}\widetilde Q_j$.
The de Rham realization is the Lie algebra of the group part
\cite[10.1.7--10.1.8]{Deligne}. In frames adapted to the vector kernels the
diagonal blocks are $df^\natural$ and $N$, and the remaining
possibly nonzero block is $\Delta$ included into $\Lie B^\natural$.
If $f=0$, then $df^\natural=0$. Otherwise apply
Theorem~\ref{pureheight} to the endomorphism of $H_1(A\times B)$
whose only nonzero block is the map induced by $f$ from $H_1(A)$
to $H_1(B)$. The product polarization has a fixed matrix, so
the Hodge norm of this endomorphism is $O(\|T\|_\infty)$.
First homology is dual to first cohomology and its de Rham
realization is the Lie algebra of the universal vector extension.
Thus in both cases
\[
 h(df^\natural)\ll 1+h(b)+\log(2+\|T\|_\infty).
\]
The restriction $L$ to the vector kernels is a block of
$df^\natural$. Lemma~\ref{lem:liftrelations} and
$\|N\|_\infty\le\|T\|_\infty$ give the same bound for
$h(\Delta)$. The height of the full array is bounded by the sum
of the block heights. Passing to the prescribed algebraic frames
costs $O(1+h(b))$ in height.

For rational $T$ let $d$ be its least positive common denominator.
The finite places contribute $\log d$ to $h(T)$, and hence
$\log d+\log(2+\|dT\|_\infty)\ll1+h(T)$. Apply the integral case
to $dT$ and divide its de Rham matrix by $d$. This costs at most
$\log d$ more.
\end{proof}

\begin{corollary}\label{cor:allmorphismheights}
The estimate of Proposition~\ref{relativeheight} holds for
rational morphisms $T$ of the Betti mixed Hodge structures of two
fixed families of $1$-motives with polarized abelian parts.
Use fixed algebraic de Rham frames and weight-adapted integral
Betti bases. On the split strata in the proof, require fixed
bases of the lattice and the torus cocharacter lattice on
$\operatorname{gr}^W_0$ and $\operatorname{gr}^W_{-2}$,
respectively, and fixed polarization matrices on
$\operatorname{gr}^W_{-1}$.
\end{corollary}

\begin{proof}
On each smooth integral stratum the lattices and the torus
character lattices become constant on a common finite \'etale
cover. Indeed their monodromy factors through the profinite
\'etale fundamental group of the normal stratum and has finite
image in the discrete group of integral automorphisms. Fix bases
there, using dual bases for characters and cocharacters. Above
an affine stratum the cover is affine and its coordinate generators
are integral over the base ring. The height inequality for roots
of fixed monic equations gives a cost of $O(1+h(b))$. Further
fixed changes of chart have the same cost.

Let $M=[L\to G]$ with torus $S\subset G$ and abelian quotient $A$.
Write $D(M)$ for its de Rham realization. The two natural maps give
a functorial injection
\[
 D(M)\ \hookrightarrow\ D([L\to A])\oplus\Lie G.
\]
Indeed their kernels are $W_{-2}D(M)$ and $F^0D(M)$ respectively,
with zero intersection since the torus has type $(-1,-1)$.
The first component of a morphism is controlled by
Proposition~\ref{relativeheight}. For the second, $\Lie G$ is the
quotient of $D([0\to G])$ by $F^0$. The Cartier dual of $[0\to G]$
is $[X^*(S)\to A^\vee]$. In the dual bases the polarization
on the dual abelian variety has fixed matrix, since it is given
by a fixed integral multiple of the inverse polarization up to
sign. Apply Proposition~\ref{relativeheight} to the dual map and
use the perfect functorial de Rham pairing
\cite[Theorem~4.3]{RHBer}. On Betti realizations the two maps
used above are the quotient by $W_{-2}$ and the transpose of
the restriction to $W_{-1}$. Their matrices have height at most
$h(T)$ in the induced bases. The injections, projections,
pairings and one-sided inverses needed to recover the full
de Rham map are fixed algebraic matrices on a finite refinement
of the charts. Their heights are $O(1+h(b))$.
\end{proof}

\section{Recovering the comparison on a moving component}
\label{sec:packet}

To verify the packet condition of Theorem~\ref{transport},
consider a $1$-motive
\[
 M=[L\longrightarrow G],\qquad
 0\longrightarrow \Gm^s\longrightarrow G\longrightarrow A
 \longrightarrow0,\qquad L=\Z^r .
\]
After the fixed spreading, the lattice and the torus are split
and $A$ is polarized. Use a weight-adapted integral Betti marking
inducing the standard bases on the lattice and cocharacter lattice
and a fixed polarization matrix on the abelian part. Adjoin
$\Q(0)$ and $\Q(1)$ as separate summands and denote the enlarged
Betti realization by $V$. Use the resulting basis
to split the weight filtration for writing matrices in blocks. The graded pieces of
$M$ in descending order are
\[
                 L_\Q,\qquad H=H_1(A,\Q),\qquad T=\Q(1)^s .
\]
The two extra summands are kept separate. All matrices on the
base are taken in fixed algebraic frames compatible with these
filtrations and decompositions. We write $C$ for the comparison
and $\sigma$ for the tautological algebraic matrix on a spread
of the point together with its periods, as in Section~\ref{sec:compare}.
Thus $C(x)=\sigma(x)$. Any fixed algebraic identities in these
matrices over $k$ that hold at $x$ hold for $\sigma$ identically,
by genericity. In particular $\sigma$ preserves the weight
filtration, all the indicated direct summands, identity frames
of constant units and the specified identifications of Tate
lines. We use the same notation for maps functorially induced
on the resulting constructions.

\subsection{Defining equations and heights of Lie algebra bases}

\begin{lemma}\label{bounded}
For fixed dimension and fixed Hodge numbers, the Mumford--Tate
groups of rational mixed Hodge structures admit equations of
bounded degree in the matrix entries defining the group as a
closed subscheme of the general linear group.
\end{lemma}
\begin{proof}
The two cocharacters of the Deligne bigrading have matrices
which are Laurent polynomials of bounded degree, including
their negative powers. Take these cocharacters and all their
conjugates by field automorphisms of $\C$ over $\Q$.
The closed group they generate descends to $\Q$, by applying
descent to each finite-dimensional polynomial ideal piece.
It is the Mumford--Tate group by the bigrading criterion used
in Theorem~\ref{mttransport}. Starting with the identity,
multiply on the right by one of the tori whenever this increases
the dimension of the closure. Each closure is irreducible and
contains the previous one. When no multiplication increases
dimension it is stable under every torus, hence is the group.
At most $(\dim V)^2$ factors are needed.

The closure of such a product in affine matrix space has ideal
obtained by eliminating a bounded number of variables from
equations of bounded degree. Use one inverse variable for each
parameter and impose $t_i u_i=1$. There is a uniform degree
bound for the elimination generators. For example, homogenize
the generators, use homogeneous Buchberger reduction with an
elimination order, and dehomogenize. To see uniform termination
in this argument, each new leading monomial strictly enlarges
the monomial ideal and the next degree is at most twice the
current maximum. The tree of possible sequences has finite
branching and no infinite path by the ascending chain condition.
For elimination after homogenizing, leave the homogenizing
variable among the retained variables. Any relation in the
original ideal homogenizes into the homogenized system after
multiplication by a power of that variable. Thus dehomogenization
loses no relation. Finally restrict to the invertible locus and
descend the bounded-degree pieces by scalar extension.
\end{proof}

Use the fixed level of Section~\ref{sec:compare}. By
\textup{(A3)} and Section~\ref{sec:real}, at each $k$-generic
point of the lifted component the Mumford--Tate group becomes
the connected arithmetic group over $\Q_2$. Transport in the
marked sheet identifies these arithmetic groups. Equality after
extension to $\Q_2$ gives equality over $\Q$, so we obtain one
group $J$ on the generic points of this sheet. By density and
continuity the Hodge actions factor through $J_\C$ everywhere
on the sheet. Lemma~\ref{bounded} supplies a uniform degree bound.
The first assertion of Theorem~\ref{transport} now gives small
bases of the spaces of equations. Differentiating at the identity
and taking the common kernel gives a small rational basis of
$\mathfrak j=\Lie J$. The tensor constructions below have fixed
dimensions and degrees.

\subsection{From arithmetic invariance to exact identities}

Let $t$ be a small rational tensor in the marking, fixed by
$J$, of either of the following types.
\begin{enumerate}
\item A tensor on $H$ and Tate lines, allowing fixed direct sums,
tensor products and duals.
\item A linear map between the Betti realizations of
$[\Z^a\to B]$ and $[\Z^b\to B']$, for polarized abelian schemes
$B,B'$. Both systems, including their markings, are obtained
by fixed constructions from the given system, with the bases
of Proposition~\ref{relativeheight}. We allow $a$ or $b$ to be zero.
\end{enumerate}
All constructions and frames are defined over the fixed field of
definition included in $E$ and are compatible in the three
realizations. Since the Hodge actions factor through $J_\C$,
$t$ has type $(0,0)$ on the sheet. In the second case it is
therefore a morphism of mixed Hodge structures. Denote its
transports to de Rham coordinates under $C$ and $\sigma$ by
$C_t$ and $\sigma_t$, respectively, using inverse transposes
on dual factors. We claim that, throughout the original packet
at sufficiently large scales,
\begin{equation}\label{exact}
                         \sigma_t(p)=C_t(p).
\end{equation}

Write $u$ for the closed point on the marking cover, $p$ for
its image on the fixed spread and $F=E(u)$. Fix one embedding
in the original packet. By Theorem~\ref{pureheight} or
Proposition~\ref{relativeheight}, the coordinates of $C_t(p)$
are algebraic and have height $O(1+h(p)+\log K)$.
Indeed, both the logarithmic height of $t$ and the logarithm of
a common denominator are $O(\log K)$ in fixed dimension. The fixed polarization matrices
give the required Hodge norm bound in the first case. For Tate
tensors of type $(0,0)$ the twists cancel.

Take a finite extension $F'/F$ containing these coordinates and,
in the second case, a field of definition of the morphism up to
isogeny. For every lift $\tau$ to $F'$ of a packet embedding put
$p_\tau=\tau(p)$. We have
\[
             \tau(C_t(p))=C_t(p_\tau)
\]
in the respective markings. Indeed, all embeddings agree on $E$.
Galois transport between the two geometric points above $u$,
combined with transport back in the marked sheet, acts on the
$2$-adic realization through the arithmetic image $\Gamma$.
Thus it fixes $t$. In the first case Deligne's absolute Hodge
theorem identifies the $2$-adic realization of the conjugate
class with this transport. In the second case the same assertion
follows by conjugating the algebraic morphism. The rational
Betti tensors agree because they agree over $\Q_2$. Comparison
now gives the displayed equality for every lift $\tau$.

The algebraic frame gives the same height bound for
$\sigma_t(p)$ and commutes with $\tau$. For a coordinate $z$
of $\sigma_t(p)-C_t(p)$ we therefore have
$|\tau(z)|=o(e^{-cK})$ for every fixed $c>0$, uniformly in
the lifted packet. This follows from \textup{(A1)},
$\sigma(x)=C(x)$ and the bounded degree of the tensor operations
with small coefficients. If $z\ne0$, the packet has mass at least
$\delta$ even over $F'$. Take $c=1$. The product formula and the
packet bound in the proof of Theorem~\ref{transport} give
\[
 \delta K\le h(z^{-1})=h(z)\ll 1+h(p)+\log K\le\delta K^\alpha ,
 \qquad \alpha<1 .
\]
This is impossible for large $K$. We obtain \eqref{exact}
simultaneously for any bounded number of such tensors.

\subsection{The graded group}

Write $J_0$ for the image on the graded system. This is the
Mumford--Tate group of the graded structure, hence reductive.
Its Lie algebra is the projection of $\mathfrak j$ and has a
small basis. We claim that for $g=\Phi(p)$,
\begin{equation}\label{graded}
                            g_0=\operatorname{gr}g\in J_0(\C).
\end{equation}
For the proof let $B$ be the space of polynomials up to the
degree in Lemma~\ref{bounded} for the graded system, with
the left action used in Section~\ref{sec:compare}. Let $I$ be
the kernel of restriction to $J_0$. It is a subrepresentation,
so reductivity gives an equivariant projector onto $I$.
Since $J_0$ is connected, the common kernel of the actions
of a small basis of $\Lie J_0$ on $\End(B)$ is $\End(B)^{J_0}$.
It has a small rational basis. Its elements are tensors of the
first type, by symmetrization in characteristic zero. By
\eqref{exact}, $g_0$ fixes this basis, hence commutes with the
projector and preserves $I$. For $f\in I$ we obtain
$f(g_0^{-1})=(R(g_0)f)(1)=0$, where $R$ is the left action
on $B$. The degree bound gives $g_0^{-1}\in J_0(\C)$, proving
\eqref{graded}.

\subsection{The two adjacent weight blocks}

Let $P$ be the group of weight-preserving automorphisms
respecting the decomposition into $M$ and the two auxiliary
summands, acting on the graded system through $J_0$ and
trivially on the lattice. By \eqref{graded} and the identities
for $\sigma$ we have $g\in P(\C)$. The kernel of $P\to J_0$
is the full group of lower block unitriangular matrices on $M$.
Put
\[
 \mathfrak d=\Hom(L_\Q,T),\qquad D=1+\mathfrak d,\qquad
 U=\Hom(L_\Q,H)\oplus\Hom(H,T).
\]
Here $\mathfrak d$ is extended by zero on the other blocks.
Send the adjacent blocks $(a,b)$ of a unitriangular element
to $(a,-b)$ in $U$. This is a surjective homomorphism with
kernel $D$. Denote the image of $\ker(J\to J_0)$ under this
map by $B_1$. It is a $J_0$-submodule and has a small basis
by projecting the corresponding Lie kernel. Indeed a closed
subgroup of a unitriangular group in characteristic zero is
connected, and its image in a vector group is its Lie image.

There is a fixed auxiliary extension
\begin{equation}\label{auxextension}
             0\longrightarrow U\longrightarrow N
                  \longrightarrow\Q(0)\longrightarrow0 .
\end{equation}
For the first block pull $M/T$ back along each basis element
of $L$ and take the fiber product over $\Q(0)$. For the second
take the Cartier dual of $W_{-1}M$, with realization
$(W_{-1}M)^\vee(1)$, and do the same for the basis of the
character lattice of the torus. Take the fiber product of the
two extensions, omitting empty blocks. For $U\ne0$ the result
is the realization of $[\Z\to A^r\times(A^\vee)^s]$. The
Cartier pairing identifies the dual in all three realizations
\cite[10.2.6, 10.2.8, 10.2.10--10.2.11]{Deligne},
\cite[Theorem~4.3]{RHBer}. Hence the construction uses only
weight subquotients, duals, the Tate line and fixed maps.
If $U=0$ then $\ker(P\to J_0)=D$ and \eqref{graded} already
gives \eqref{modcentral}.

Suppose $U\ne0$. Fix a rational lift $e_0$ of $1$ in $N$ in
the marking. The unitriangular element with adjacent blocks
$(a,b)$ translates $e_0$ by $(a,-b)$, since the action on the
dual is by inverse transpose.
The action of $J$ on $N/B_1$ then factors through $J_0$.
By complete reducibility there is a lift $e_0+c$, $c\in U$,
fixed modulo $B_1$. There is also a $J_0$-equivariant
projection $R:U\to U$ with kernel $B_1$. Both can be chosen
small. For $c$ impose $X(e_0+c)\in B_1$ for a small basis
$X$ of $\mathfrak j$. For $R$ impose
\[
        R B_1=0,\qquad (R-1)U\subset B_1,\qquad
        [R,\Lie J_0]=0
\]
in the representation on $U$. These consistent rational linear
systems have small solutions by elimination. The first two
conditions give $R^2=R$ and $\ker R=B_1$. The map
\[
          N\longrightarrow U,\qquad
          y+t e_0\longmapsto R(y-tc)
\]
is $J$-equivariant. Indeed, modulo $B_1$ it projects along
the fixed vector $e_0+c$ and $R$ identifies $U/B_1$ with a
$J_0$-submodule of $U$. This is a small map of the second type
in \eqref{exact}, with target $[0\to A^r\times(A^\vee)^s]$.
Hence $g$ respects it. Choose $j\in J(\C)$ above $g_0$.
The translation by $j^{-1}g$ on $N$ lies in $\ker R=B_1$.
Removing a lift of this translation in $\ker(J\to J_0)$
leaves an element of $D$. Thus
\begin{equation}\label{modcentral}
                              g\in J(\C) D(\C).
\end{equation}

\subsection{The block from the lattice to the torus}

The subgroup $D$ is central in the unitriangular kernel.
We recover the class of its Lie algebra component modulo
$\mathfrak j$ from the Hodge filtration.

\begin{lemma}\label{lastlemma}
Let $F_B^0$ be the Betti Hodge step at a point of the sheet.
Suppose $g=j(1+a)$ for $j\in J(\C)$ and $a\in\mathfrak d_\C$.
Put $F=g^{-1}F_B^0$. Consider the linear system for $X$
\begin{equation}\label{linsys}
 X\in\mathfrak j_\C+\mathfrak d_\C,\qquad XF=0,\qquad
                (X+1)V_\C\subset F .
\end{equation}
It has a solution, and every solution has class $-a$ modulo
$\mathfrak j_\C$.
\end{lemma}
\begin{proof}
Let $Y\in\mathfrak j_\C$ be the infinitesimal first cocharacter
of the Deligne splitting, acting by $p$ on $I^{p,q}$. Its only
possible eigenvalues are $0,-1$ and its kernel is $F_B^0$.
It induces zero on $\operatorname{gr}^W_0$ and acts as $-1$
on $W_{-2}$. The same is true of $Z=j^{-1}Yj$. Thus
$[Z,b]=-b$ for every $b\in\mathfrak d_\C$, since $b$ factors
through $\operatorname{gr}^W_0$ with image in $W_{-2}$. As
$aZa=0$, we have
\[
             X_0=g^{-1}Yg=(1-a)Z(1+a)=Z-a .
\]
The eigenspaces of $X_0$ show that it solves \eqref{linsys}.
For any other solution $X$, put $B=X-X_0$. Then $BF=0$ and
$BV_\C\subset F$, so $X_0B=0$ and $BX_0=-B$. Moreover $B$
preserves weights, $F$ surjects onto $\operatorname{gr}^W_0$
and $F\cap W_{-2,\C}=0$. Hence $B$ has image in $W_{-1,\C}$
and kills $W_{-2,\C}$. This gives $aB=Ba=0$ and
$[Z,B]=[X_0,B]=B$. On the quotient
$(\mathfrak j_\C+\mathfrak d_\C)/\mathfrak j_\C$ the action of
$\operatorname{ad}Z$ is $-1$. Thus the class of $B$ equals
its negative and is zero.
\end{proof}

\begin{proposition}\label{packetproved}
Under \textup{(A1)--(A3)}, the original packet satisfies
$\Phi(p)\in J(\C)$ at every sufficiently large scale.
\end{proposition}
\begin{proof}
At each packet point put $g=\Phi(p)$. By \eqref{modcentral}
we may apply Lemma~\ref{lastlemma} with
\[
 F=g^{-1}F_B^0=\sigma(p)^{-1}F^0_{\dR,p}.
\]
This space has algebraic frames on fixed charts. Take a small
rational basis of the annihilator of $\mathfrak j$ in
$\End(V)^\vee$. For each basis functional $\ell$, the value
$\ell(X)$ is independent of the solution of \eqref{linsys}.
Use the small basis of $\mathfrak j$ and a fixed basis of
$\mathfrak d$ to parametrize $X$. Choose a nonzero minor of
maximal rank, set the remaining variables to zero and solve by
Cramer's rule. After clearing the fixed frame denominators,
$\ell(X)=A(p)/B(p)$ for polynomials of low bit size with
$B(p)\ne0$. This also covers rank zero with the empty minor.
There are only finitely many pivot patterns in these fixed
dimensions, and $|B(p)|\le\exp(K^{o(1)})$ on the bounded chart.

The Deligne splitting varies continuously near $x$, so $Y$ is
uniformly bounded. By \textup{(A1)}, $g-1=o(e^{-cK})$ for all
$c>0$. As $\ell(Y)=0$, it follows that
\[
 A(p)=B(p)\ell(g^{-1}Yg-Y)=o(e^{-cK})\qquad(c>0).
\]
The polynomial gap in \textup{(A1)} forces $A(p)=0$ for each
choice with $B(p)\ne0$. Therefore all these functionals vanish
on $X_0$ and $a\in\mathfrak j_\C\cap\mathfrak d_\C$.
Since $a^2=0$, $1+a=\exp(a)$ belongs to $J(\C)$, as required.
\end{proof}

\section{The period inequality and its tensor consequences}
\label{sec:conclusion}

\begin{proof}[Proof of Theorem~\ref{main}]
By Andr\'e's theorem \cite[Theorem~1.2.1]{Andre}, Hodge
realization identifies the motivic group of each object of
$\mathcal M_1^\otimes(K_0)$ with its Mumford--Tate group.
If $K_0$ has infinite transcendence degree, the inequality is
automatic. Assume henceforth that $\trdeg_\Q K_0$ is finite.

Fix $N$ and choose a finite sum of $1$-motives generating a
tensor category containing $N$. Adjoin $\Q(0)$ and $\Q(1)$
and denote the resulting sum by $M$. Write $N=N_1/N_0$ for
subobjects $N_0\subset N_1$ of a finite direct sum
$\mathcal T(M)$ of tensor words in $M$ and its dual.
Choose a finite tuple $b$ in $K_0$ containing a transcendence
basis over $k$ and all coefficients needed for the family, its
polarization, the algebraic frames, the de Rham maps of this
presentation and the linear extension $r$ used below.
In particular $K_0/k(b)$ is algebraic.

Let $W$ be a smooth affine open in the $k$-locus of
$x=(b,P_M)$, with the determinant inverted. After shrinking,
the family is defined over a smooth open of the locus of $b$.
Write $\sigma$ for the matrix coordinate on $W$. Locally the
analytic comparison $C$ in the marking at $x$ is pulled back
from the parameter space of $b$. We may work in the adapted
frames of Section~\ref{sec:packet}. Indeed, a change of frames
replaces $C,\sigma$ by $A(b)CS,A(b)\sigma S$, with $S$ a
constant rational matrix. It induces a local isomorphism of
the loci and conjugates $\Phi$ and the Betti group by $S^{-1}$.
A fixed \'etale lift also identifies the tangent spaces.
If $\dim W=0$, \eqref{fixed} would give $\dim\MT(M)=0$,
contrary to the Tate summand. Thus we can take a nonconstant
coordinate for $f$ in \textup{(A1)}. Proposition~\ref{packetproved}
and Theorems~\ref{transport} and~\ref{mttransport} give
\begin{equation}\label{inclusion}
 \Lie\MT(M)_\C\ \subset\
  \im\left(d(C^{-1}\sigma)_x:T_xW\longrightarrow
                                      \End(V_\C)\right).
\end{equation}
To pass to $N$, choose a rational linear section $i$ of
$N_{1,B}\to N_B$ and view it as a map into $\mathcal T(M_B)$,
where the subscript $B$ denotes Betti realization. Extend the
de Rham quotient map on $N_{1,\dR}$ to a linear map $r(b)$ on
$\mathcal T(M_{\dR})$ using the chosen frames. The conditions that
$\mathcal T(\sigma)$ carry the two Betti subspaces to their de
Rham counterparts hold at $x$ and hence on an open of $W$
by genericity. The induced matrix is
\[
                  r(b)\,\mathcal T(\sigma)\,i .
\]
Its value at $x$ is $P_N$. Let $W_N$ be the $k$-locus of
$(b,P_N)$ with matrix coordinate $\sigma_N$. The formula
defines a dominant rational map $u\colon W\to W_N$, regular at
$x$, with $\sigma_N\circ u=r(b)\mathcal T(\sigma)i$.

Let $E_x$ be the inverse image of $\Lie\MT(M)_\C$ under
$d\Phi_x$. The representation $\rho_N$ of $\MT(M)$ on $N_B$
has image $\MT(N)$ by the Tannakian description of the group.
Its differential is surjective onto $\Lie\MT(N)_\C$ in
characteristic zero. By \eqref{inclusion} the composite
$d\rho_N\circ d\Phi_x$ on $E_x$ is therefore surjective.

If $v\in E_x\cap\ker du_x$, then $db_x(v)=0$ and both $r(b)$
and $C$ have zero derivative along $v$. Hence
$d\Phi_x(v)=P_M^{-1}d\sigma_x(v)$. This endomorphism acts on
$\mathcal T(M_B)$ by the differentiated tensor representation
and preserves the two Betti subspaces. Differentiating the
formula for the quotient matrix gives
\[
 0=P_N^{-1}d(\sigma_N\circ u)_x(v)
   =d\rho_N\bigl(d\Phi_x(v)\bigr).
\]
Thus the surjection factors through $du_x(E_x)$. The point
$u(x)$ is generic and smooth on $W_N$, so
\[
 \dim\MT(N)\le\dim du_x(E_x)\le\dim W_N
    =\trdeg_k k(b,P_N)=\trdeg_\Q K_0(P_N).
\]
The last equality uses the algebraicity of $K_0/k(b)$.

For the original sum of $1$-motives, take the projection to
its block, retaining the parameters $b$. Its analytic comparison
pulls back from the locus of that block and $b$. The chain rule
therefore identifies the projected differential in
\eqref{inclusion} with the differential for the summand composed
with the tangent map of this projection. The Lie projection is
surjective, which proves the differential assertion for the
original sum.
\end{proof}

\begin{corollary}\label{allone}
Assume \textup{(A1)--(A3)}. For any subfield $F\subset\C$ and
any $1$-motive $M/F$, with full period matrix $P_M$ in an
$F$-basis on the de Rham side,
\[
             \trdeg_\Q F(P_M)\ge\dim\MT(M).
\]
In particular the semi-abelian analogue of Schanuel's conjecture
of Bertolin, Philippon, Saha and Saha holds under these hypotheses.
\end{corollary}
\begin{proof}
Let $K_0$ be the algebraic closure of $F$ in $\C$.
Then $K_0(P_M)/F(P_M)$ is algebraic and the Betti Hodge
structure is unchanged. Apply Theorem~\ref{main}. For the
semi-abelian assertion use \cite[Conjecture~4.5 and
Proposition~4.6]{BPSS}, including the defining field and
the periods of the entire $1$-motive.
\end{proof}

\subsection*{Example}
Suppose a polarized abelian variety of dimension $g>0$ has
Mumford--Tate group $\mathrm{GSp}_{2g}$. The lower bound for
its parameters and periods together is $2g^2+g+1$.
For a $1$-motive with this abelian quotient, lattice rank $r$,
torus rank $s$ and full weight-lowering unitriangular kernel,
the bound becomes
\[
                      2g^2+g+1+2g(r+s)+rs .
\]
For $g=2$ and $r=s=1$ this gives $11+8+1=20$. The three
terms count the dimensions of the graded group, the two
adjacent blocks and the block from the lattice to the torus,
respectively.

\section*{AI disclosure}
GPT-6.3 Astra provided the proof under hypotheses
\textup{(A1)--(A3)}. The authors revised and formalized the proof.

\end{document}